\documentclass{amsart}
\usepackage[margin=1in]{geometry}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hyphens]{url}
\usepackage{verbatim}

\ifdefined\Umathchar
  \def\DeclareUnicodeCharacter#1#2{%
    \catcode"#1=\active
    \begingroup\lccode`\~="#1\lowercase{\endgroup\def~}{#2}%
  }
\fi

\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{02E2}{\ensuremath{^{\mathrm{s}}}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2083}{\ensuremath{_3}}
\DeclareUnicodeCharacter{208A}{\ensuremath{_+}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}
\DeclareUnicodeCharacter{2224}{\ensuremath{\nmid}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{224D}{\ensuremath{\asymp}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2261}{\ensuremath{\equiv}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{226A}{\ensuremath{\ll}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{2A7D}{\ensuremath{\leqslant}}
\DeclareUnicodeCharacter{2A7E}{\ensuremath{\geqslant}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{statement}[theorem]{Statement}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[The coprimality convention in a theorem of Halupczok]{Making the coprimality convention explicit in a mean value theorem of Halupczok for the ternary Goldbach problem}
\author{Steve Hubbard}
\address{Independent Researcher}

\begin{document}
\sloppy

\begin{abstract}
Theorem 1.2 of Halupczok (2013) is a Bombieri-Vinogradov type mean value theorem for the ternary Goldbach problem with one prime in an arithmetic progression and two primes in short intervals. Her proof works with residue classes $a \bmod q$ coprime to the modulus, as stated on p.~344 of her paper, and this convention needs to be written explicitly into the statement, because without it the printed bound fails: for $a = q = 3$ and large admissible parameters the prime sum is $0$ while the printed main term is at least $\tfrac{9}{16} Y_1 Y_2$. We give two closely related explicit formulations, Formulation~A and Formulation~B, show that Formulation~A implies Formulation~B, and prove both from Theorems~2.1 and~2.3 of her paper, by a written proof in which her Lemma~2.1 is replaced by a divisor moment; these two theorems in turn follow from two cited inputs, Hypothesis~H1 and Hypothesis~H2. Here Hypothesis~H1 is a uniform reading of a printed remark of Perelli, Pintz and Salerno, supported by a reading of the proof, and Hypothesis~H2 is assembled from displays of Perelli and Pintz and is not a numbered statement. In both formulations the exponent $B$ of the logarithm in the bound on the moduli may depend on the exponents of the short intervals as well as on $A$, while in the printed theorem it depends on $A$ only, and Formulation~B assumes $Q \le X_1$, which holds automatically for large parameters. The supplement of Theorem~1.2 with a maximum over $a$ is not covered. By our reading, the later results of Halupczok's paper use only coprime residue classes and are unaffected.
\end{abstract}

\maketitle

\section{Introduction}

Here and below, JTNB numbering refers to the published version \cite{H}. In \cite{H} (preprint \cite{H-arXiv}), Halupczok proves a Bombieri-Vinogradov type mean value theorem for the ternary Goldbach problem, extending classical mean value results to the ternary setting in which one prime is restricted to an arithmetic progression $p_1 \equiv a \pmod q$ and two primes lie in short intervals. We warmly credit and thank Halupczok for this work: her paper supplies the structure of the argument and quotes the two deep inputs, and our proof follows her proof of Theorem~1.2, with the changes listed in Section~\ref{sec:differences}.

\begin{theorem}[Main theorem of this note]\label{thm:main}
Assume Hypothesis~H1 and Hypothesis~H2, the two cited inputs described in Section~3.1. Then Formulation~A of Section~3, the coprime form of JTNB Theorem~1.2, holds, and Formulation~B of Section~3, the form over all $q \le Q$, under the extra hypothesis $Q \le X_1$, with main term $0$ when $(a, q) > 1$, holds. Alternatively, both follow from JTNB Theorems 2.1 and 2.3 as quoted in \cite{H}, by the proof in Section~3.2. In each case the exponent $B$ in the condition $Q \ll Y_1 X_1^{-1/2} L^{-B}$ of Section~2 may depend on $\varepsilon$, $\varepsilon_1$ and $\varepsilon_2$ as well as on $A$.
\end{theorem}

The numbering of the preprint \cite{H-arXiv} and the published paper \cite{H} correspond as follows:
\begin{center}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
arXiv:1212.4406 v1 \cite{H-arXiv} & JTNB 2013 \cite{H} & JTNB page \\
\midrule
Theorem 2 & Theorem 1.2 & pp.~333 to 334 \\
Theorem 2, last line & Theorem 1.2, last line & p.~334 \\
Theorem 3 & Theorem 2.1 & p.~338 \\
Theorem 5 & Theorem 2.3 & p.~339 \\
Corollary 4 & Corollary 1.4 & p.~334 \\
\bottomrule
\end{tabular}
\end{center}

In the proof of Theorem~1.2, Halupczok works with residue classes coprime to the modulus, stating on \cite[p.~344]{H} that ``we used $(q, a) = 1$ in the last step, what we can assume w.l.o.g., else (4.2) holds true clearly'', where (4.2) is the asserted bound with the singular series in its main term truncated at $s \le L^C$. Our change is to carry that convention into the theorem statement: for $(a, q) > 1$ and $1 \le q \le X_1$ the inner ternary prime sum vanishes while the printed Euler product $T(n, q, a)$ need not vanish, as for $a = q = 3$, so, read literally with $a = 3$ and $Q \ge 3$, the term $q = 3$ alone is at least $\tfrac{9}{16} Y_1 Y_2$ and the printed bound fails for large parameters, as shown in Remark~\ref{rem:convention}; the convention repairs this. Section~3 writes the convention in two ways: by restricting the outer sum to moduli coprime to $a$, Formulation~A, and by setting the main term to $0$ for the other moduli, Formulation~B, just as display (1.1) of \cite[p.~335]{H} does for the binary singular series $S(r, q, a)$. By our reading, all later results of \cite{H} apply Theorem~1.2 only to residue classes coprime to the modulus and are unaffected.

The convention itself is Halupczok's. Beyond recording it, this note adds two explicit pieces: the implication from Formulation~A to Formulation~B, and the treatment of the moduli with $(a, q) > 1$, for which the prime sum vanishes when $q \le X_1$ while the printed main term need not.

We state plainly that the binary Goldbach conjecture remains open and that this note makes no progress on it. The ternary Goldbach problem was settled by Helfgott in 2013 \cite{Helfgott}, which this note does not use.

\section{The printed statement and the coprimality convention}

We first recall JTNB Theorem 1.2 as printed in \cite[pp.~333 to 334]{H}, with the conventions of \cite[pp.~331 to 332]{H}: $\varepsilon, \varepsilon_1, \varepsilon_2 > 0$ and $A > 0$ are given, $B = B(A) > 0$ depends only on $A$, the variables $X_i, Y_i$ are sufficiently large in terms of $A$ and $\varepsilon, \varepsilon_1, \varepsilon_2$, and all implied constants may depend on $A, \varepsilon, \varepsilon_1, \varepsilon_2$. Suppose that
\[
  X_1 \ge Y_1 \gg X_1^{3/5 + \varepsilon_1}, \qquad
  X_2 \ge Y_2 \gg X_2^{7/12 + \varepsilon_2},
\]
\[
  Y_2^{1/3 + \varepsilon} \ll Y_1 \ll Y_2 \asymp n - X_1 - Y_1 - X_2 - Y_2 \ge 0,
\]
with $n$ a large positive odd integer and with $X_1, Y_1, X_2, Y_2$ sufficiently large, by the convention of \cite[p.~332]{H}, and
\[
  Q \ll Y_1 X_1^{-1/2} L^{-B}, \qquad
  Q \ll Y_1^{3/2} (n - X_1)^{-1/2},
\]
where $B = B(A)$ and $L = \log Y$ as printed on \cite[p.~332]{H}. The printed text does not say which $Y$ is meant; reading $Y$ as $Y_2$, so $L = \log Y_2$, is ours, and since $Y_2^{1/3+\varepsilon} \ll Y_1 \ll Y_2$, reading $\log Y_1$ instead would change only implied constants. The printed conclusion asserts that for any fixed integer $a$ with $a \le n - X_1 - Y_1$,
\[
  \sum_{q \le Q} \left| \sum_{\substack{p_1 + p_2 + p_3 = n \\ p_i \in [X_i, X_i + Y_i],\ i = 1, 2 \\ p_1 \equiv a \pmod q}} \log p_1 \log p_2 \log p_3 - T(n, q, a) Y_1 Y_2 \right| \ll Y_1 Y_2 L^{-A},
\]
where $[X, X + Y]$ denotes the set of integers $m$ satisfying $X < m \le X + Y$. The theorem ends with a supplement: if $Q \ll Y_1^{1/2}$ is assumed instead of $Q \ll Y_1^{3/2} (n - X_1)^{-1/2}$, then $\max^*_{a(q)}$, the maximum over the reduced residues $a$ modulo $q$ \cite[p.~331]{H}, can be inserted after the sum over $q$; this supplement is not covered here. In the printed statement, the singular series $T(n, q, a)$ is $1/\varphi(q)$ times the product over all primes $p$ of a local factor equal to $1 - 1/(p - 1)^2$ if $p \mid n$ and $p \nmid q$, or if $p \nmid n - a$ and $p \mid q$; equal to $1 + 1/(p - 1)^3$ if $p \nmid n$ and $p \nmid q$; and equal to $p/(p - 1)$ otherwise. Written out as a displayed formula, this is
\begin{equation}\label{eq:T-def}
  T(n, q, a) = \frac{1}{\varphi(q)} \prod_{p}
  \begin{cases}
    1 - \dfrac{1}{(p - 1)^2} & \text{if } (p \mid n \text{ and } p \nmid q) \text{ or } (p \nmid n - a \text{ and } p \mid q), \\[8pt]
    1 + \dfrac{1}{(p - 1)^3} & \text{if } p \nmid n \text{ and } p \nmid q, \\[8pt]
    \dfrac{p}{p - 1} & \text{otherwise.}
  \end{cases}
\end{equation}

Whereas the binary singular series $S(r, q, a)$ of display (1.1) of \cite[p.~335]{H} is explicitly set to $0$ when $(a, q) > 1$, the printed definition \eqref{eq:T-def} of $T(n, q, a)$ gives the Euler product directly, and the coprimality convention is stated in the proof on \cite[p.~344]{H}:
\begin{quote}
``we used $(q, a) = 1$ in the last step, what we can assume w.l.o.g., else (4.2) holds true clearly''.
\end{quote}

\begin{remark}[Why the convention is stated]\label{rem:convention}
An explicit statement must specify what happens when $(a, q) > 1$. For example, with $a = q = 3$ and $X_1 > 3$, the prime sum is empty and equal to $0$ (as holds whenever $1 \le q \le X_1$ and $(a, q) \neq 1$, since any prime $p_1 \equiv a \pmod q$ divides $(a, q) \le q \le X_1$), while the printed product $T(n, 3, 3)$ in \eqref{eq:T-def} is positive for every odd $n$, as shown below. The convention $(q, a) = 1$, as used in the proof on \cite[p.~344]{H}, is what makes the two sides match.

Let $n$ be odd and take $q = a = 3$ in \eqref{eq:T-def}, so $\varphi(3) = 2$. At $p = 2$ we have $2 \nmid n$ and $2 \nmid 3$, so the local factor is $1 + 1/(2-1)^3 = 2$. At $p = 3$ we have $3 \mid q$: if $3 \nmid n$ then $3 \nmid n - 3$ and the factor is $1 - 1/4 = 3/4$; if $3 \mid n$ then $3 \mid n - 3$, neither of the first two cases applies, and the factor is $3/2$. At each prime $p \ge 5$ we have $p \nmid q$, so the factor is $1 - (p-1)^{-2}$ if $p \mid n$ and $1 + (p-1)^{-3}$ otherwise; in both cases it is at least $1 - (p-1)^{-2} > 0$. Since $\sum_p (p-1)^{-2} < \infty$, the product converges absolutely, and
\[
  T(n, 3, 3) = \tfrac{1}{2} \cdot 2 \cdot f_3 \prod_{p \ge 5} f_p \ \ge\ \tfrac{3}{4} \prod_{p \ge 5} \Bigl(1 - \frac{1}{(p-1)^2}\Bigr) \ \ge\ \tfrac{3}{4} \prod_{m \ge 4} \Bigl(1 - \frac{1}{m^2}\Bigr) = \tfrac{3}{4} \cdot \tfrac{3}{4} = \tfrac{9}{16},
\]
where $f_p$ is the local factor at $p$ and $f_3 \ge 3/4$. The second inequality holds because the numbers $p - 1$ with $p \ge 5$ prime are distinct integers $m \ge 4$ and every factor $1 - m^{-2}$ lies in $(0, 1)$. The last product follows from the telescoping identity $\prod_{m=2}^{M} (1 - m^{-2}) = (M+1)/(2M)$, which gives $\prod_{m \ge 2} (1 - m^{-2}) = 1/2$ and hence $\prod_{m \ge 4} (1 - m^{-2}) = \frac{1/2}{(3/4)(8/9)} = 3/4$. So $T(n, 3, 3) \ge 9/16 > 0$ for every odd $n$.

The printed bound therefore fails as written. Fix $\varepsilon, \varepsilon_1, \varepsilon_2$ small, let $Y$ be a large integer, put $X_1 = Y_1 = X_2 = Y_2 = Y$, and let $n$ be the odd one of the integers $5Y$, $5Y + 1$. Then $n - X_1 - Y_1 - X_2 - Y_2 \in \{Y, Y+1\}$, all the size conditions hold, $a = 3 \le n - X_1 - Y_1$, and $Q = 3$ satisfies both bounds on $Q$, since $Y_1 X_1^{-1/2} L^{-B} = Y^{1/2} L^{-B}$ and $Y_1^{3/2} (n - X_1)^{-1/2} \gg Y$ both tend to infinity. No prime $p_1 \equiv 3 \pmod 3$ lies in $(Y, 2Y]$, so the term $q = 3$ on the left, and hence the whole left side, is at least $T(n, 3, 3) Y_1 Y_2 \ge \tfrac{9}{16} Y^2$, which is not $\ll Y^2 L^{-A}$.
\end{remark}

\section{The explicit formulations and proof sketch}

There are two natural and closely related ways to write the coprimality convention into the statement of JTNB Theorem 1.2. We state the two explicit formulations below; Theorem~\ref{thm:main} proves both, assuming the two cited inputs described in Section 3.1.

\begin{statement}[Formulation A, the coprime reading]\label{thm:formulationA}
Assume the hypotheses of JTNB Theorem 1.2, with an exponent $B > 0$ that may depend on $A$, $\varepsilon$, $\varepsilon_1$ and $\varepsilon_2$. Then for any fixed integer $a$ with $a \le n - X_1 - Y_1$,
\[
  \sum_{\substack{q \le Q \\ (a, q) = 1}} \left| \sum_{\substack{p_1 + p_2 + p_3 = n \\ p_i \in [X_i, X_i + Y_i],\ i = 1, 2 \\ p_1 \equiv a \pmod q}} \log p_1 \log p_2 \log p_3 - T(n, q, a) Y_1 Y_2 \right| \ll Y_1 Y_2 L^{-A}.
\]
\end{statement}

\begin{statement}[Formulation B, the zeroed reading]\label{thm:formulationB}
Assume the hypotheses of JTNB Theorem 1.2, with an exponent $B > 0$ that may depend on $A$, $\varepsilon$, $\varepsilon_1$ and $\varepsilon_2$, together with the additional hypothesis $Q \le X_1$. Define
\[
  T_0(n, q, a) =
  \begin{cases}
    T(n, q, a) & \text{if } (a, q) = 1, \\
    0 & \text{otherwise,}
  \end{cases}
\]
analogously to $S(r, q, a)$ in display (1.1) of \cite[p.~335]{H}. Then for any fixed integer $a$ with $a \le n - X_1 - Y_1$,
\[
  \sum_{q \le Q} \left| \sum_{\substack{p_1 + p_2 + p_3 = n \\ p_i \in [X_i, X_i + Y_i],\ i = 1, 2 \\ p_1 \equiv a \pmod q}} \log p_1 \log p_2 \log p_3 - T_0(n, q, a) Y_1 Y_2 \right| \ll Y_1 Y_2 L^{-A}.
\]
\end{statement}

Unconditionally, Formulation~A implies Formulation~B: when $Q \le X_1$, every modulus $1 \le q \le Q$ with $(a, q) \neq 1$ satisfies $q \le X_1$, so both the ternary prime sum and $T_0(n, q, a)$ are equal to $0$. The exponent $B$ is the same in both. The hypothesis $Q \le X_1$ has no other role. It is not a true addition to the hypotheses of JTNB Theorem~1.2. Write $c_0, \dots, c_6$ for the implied constants in the hypotheses of that theorem up to the first bound on $Q$, in the order displayed, and $Y_0$ for the size threshold on $Y_1, Y_2$. When $Y_0$ is chosen after $c_0, \dots, c_6$, taking $Y_0 \ge \max(e, c_6^2)$ gives $X_1 \ge Y_1 \ge Y_0$, $\log Y_2 \ge 1$ and $Q \le c_6 Y_1 X_1^{-1/2} \le c_6 X_1^{1/2} \le X_1$, where $c_6$ is the implied constant in $Q \ll Y_1 X_1^{-1/2} L^{-B}$. So a form of Formulation~B without $Q \le X_1$ follows at once, at the cost of a larger $Y_0$. Statement~\ref{thm:formulationB} keeps $Q \le X_1$ as an explicit hypothesis so that the implication from Formulation~A to Formulation~B holds directly.

\subsection{The main theorem and the two cited inputs}

To state the main result, we first describe the two cited analytic inputs on which Halupczok's proof rests. Because \cite{H} itself quotes two auxiliary theorems from the literature (JTNB Theorems 2.1 and 2.3), our argument replaces each quoted theorem by a deduction from its printed source:

\begin{enumerate}
\item \textbf{First cited input (Hypothesis H1).} JTNB Theorem 2.1 (arXiv Theorem 3, \cite[p.~338]{H}) is deduced from Hypothesis~H1, proved as an implication. Here Hypothesis~H1 represents the printed \textsc{Remark} of Perelli, Pintz and Salerno \cite[p.~530]{PPS}, with their display (2) \cite[p.~529]{PPS}, in its uniform reading: one implied constant for all $x^{3/5}(\log x)^D \le y \le x$. Display (2) asserts that
\[
  \sum_{q \le Q} \max_{(a, q) = 1} \max_{h \le y} \max_{x/2 < z \le x} \Bigl| \psi(z + h; q, a) - \psi(z; q, a) - \frac{h}{\varphi(q)} \Bigr| \ll \frac{y}{(\log x)^A},
\]
where $y = x^\theta$ and $Q = x^\psi (\log x)^{-B}$; the exponent $\psi$ is not to be confused with the function $\psi(z; q, a)$, and $D$ above is the constant $C = C(A)$ of the Remark quoted below. Their printed \textsc{Theorem} \cite[p.~530]{PPS} reads:
\begin{quote}
``The estimate (2) holds if $\psi \leqslant \theta - 1/2$ and $\theta > 3/5$.''
\end{quote}
Immediately below it, their printed \textsc{Remark} \cite[p.~530]{PPS} reads:
\begin{quote}
``Indeed, as it is clear from the proof, we obtain (2) if (3) holds and $y \geqslant x^{3/5}(\log x)^C$, $C = C(A)$'',
\end{quote}
where (3) is $\psi \leqslant \theta - 1/2$.

\begin{remark}[On the uniform reading of the Remark of Perelli, Pintz and Salerno]
The uniform reading was checked by reading the proof in \cite[pp.~531 to 538]{PPS}: every implied constant in that proof is either absolute or depends on $A$ only, with the sole exception of $\delta = \delta(\theta)$ in display (5) on p.~531, which is taken from Huxley and Iwaniec \cite{HI} for small $Q$. It can be taken absolute, for the following reason. Display (5) of \cite[p.~531]{PPS} says that one may assume $Q \gg x^{\delta}$, because the smaller moduli are already covered by the theorem of Huxley and Iwaniec. So $\delta$ may be any fixed positive number for which that theorem covers $Q \le x^{\delta}$ at every $y$ in the range. For $y = x^{\theta}$ with $7/12 < \theta \le 29/48$, their estimate holds with $Q = x^{\psi}$ and $\psi < 3\theta - 7/4$ \cite[p.~189, display (1.6)]{HI}, with an implied constant depending on $\theta$ and $A$; it is stated there for $\pi$ and the logarithmic integral, and \cite[p.~530]{PPS} quotes the range for the form with $\psi(x)$. Fix $\theta = 3/5$, so that $\psi < 1/20$, and take $\delta = 1/40$. For larger $y$, cover $(z, z + h]$ by at most $y x^{-3/5} + 1$ windows of length at most $x^{3/5}$, apply the estimate at $\theta = 3/5$ to each, with $x$ replaced by $2x$ where needed, and add the bounds. The window length does not depend on $y$, and therefore neither do $\delta$ and the implied constant. This remark explains why we expect the uniform reading to hold. It is not used in any proof: Hypothesis~H1 is assumed as stated, and this note does not reprove it.
\end{remark}

\item \textbf{Second cited input (Hypothesis H2).} JTNB Theorem 2.3 (arXiv Theorem 5, \cite[p.~339]{H}) is deduced from Hypothesis~H2, proved as an implication. Here Hypothesis~H2 is the Goldbach analogue of Theorem 3 of Perelli and Pintz \cite[p.~44]{PP}. It is not a numbered statement of that paper: Perelli and Pintz write out the proof only for the Goldbach problem \cite[p.~41]{PP} and state the $2k$-twin analogue as their Theorem~3 \cite[p.~44]{PP}; the bound below is the Goldbach argument at general $Y$, which they do not state as a theorem. Specifically, the Goldbach mean square bound follows from their displays (1) and (3) on p.~44, which reduce it to displays (4) and (5); they prove (4) for $N^{7/12 + \varepsilon} \le Y \le N$ in \S4 (p.~45) and (5) for $Y \ge Y_0(A, \varepsilon)$ and $H \ge Y^{1/3 + \varepsilon}$ in \S5 (p.~46), with $H = Y^{1/3 + \varepsilon}$ chosen on p.~44. On p.~339 of \cite{H}, Halupczok writes ``it can be shown (cp.\ [11, Thm.~3])'' and ``The proof in [11] can be adapted'', where her [11] is \cite{PP}, so JTNB Theorem 2.3 is her stated adaptation. We note clearly that this is a weaker citation than a numbered theorem.
\end{enumerate}

Concretely, Hypothesis~H2 is the hypothesis that for $\varepsilon, A > 0$, $N \ge N_0(\varepsilon, A)$, $N^{7/12 + \varepsilon} \le Y \le N$ and $H = Y^{1/3 + \varepsilon}$, the sum over $N < 2m \le N + H$ of $|R^*(2m) - M^*(2m)\mathfrak{S}(2m)|^2$ is $\ll H Y^2 (\log N)^{-A}$, with $R^*$ and $M^*$ as on p.~43 of \cite{PP} and $\mathfrak{S}$ as on p.~41 of \cite{PP}. So Hypothesis~H2 is the conclusion of that argument at general $Y$, the case Perelli and Pintz treat and Halupczok adapts on p.~339 of \cite{H}, and it is taken as a hypothesis rather than reproved.

The displays of \cite[pp.~44 to 46]{PP} fit together as follows. In this paragraph $L = \log N$, as in \cite{PP}, and not $\log Y_2$. Here $S_1$, $S_2$, the major arcs $\mathfrak{M}$ and the minor arcs $\mathfrak{m}$ are as on p.~43 of \cite{PP}, and $\|t\|$ is the distance from $t$ to the nearest integer. As they do, take $N$, $Y$, $H$ to be integers and $\varepsilon$ small. Display (1) bounds the mean square in Hypothesis~H2 by $\sum_{\mathfrak{m}} + \sum_{\mathfrak{M}}$, the contributions of the minor and major arcs. Display (4) is the bound $\sum_{\mathfrak{M}} \ll H Y^2 L^{-A}$. Display (3) reads
\[
  \sum_{\mathfrak{m}} \ll (YL)^{3/2} \sup_{\xi \in [0,1]} \Bigl( \int_{\mathfrak{m}} |S_2(\alpha)|^2 \min\Bigl(H, \frac{1}{\|2(\alpha - \xi)\|}\Bigr)^{2} d\alpha \Bigr)^{1/2},
\]
and display (5) bounds $\int |S_2(\alpha)|^2 \, d\alpha$ over $(\xi - 1/H, \xi + 1/H) \cap \mathfrak{m}$ by $\ll Y L^{-2A-3}$, uniformly in $\xi$, with intervals read modulo $1$. To pass from (5) to the integral in (3), write $\alpha = \xi + j/2 + t \pmod 1$ with $j \in \{0, 1\}$ and $|t| \le 1/4$, so that $\|2(\alpha - \xi)\| = 2|t|$, and split according to $k/H \le |t| < (k+1)/H$ for $k \ge 0$. Each such set lies in two intervals of length $1/H$, to each of which (5) applies, and on it the weight is at most $H$ if $k = 0$ and $H/(2k)$ if $k \ge 1$. Since $\sum_{k \ge 1} k^{-2}$ converges, the integral in (3) is $\ll H^2 Y L^{-2A-3}$. Hence $\sum_{\mathfrak{m}} \ll (YL)^{3/2} (H^2 Y L^{-2A-3})^{1/2} = H Y^2 L^{-A}$, and together with (1) and (4) this is the bound of Hypothesis~H2.

The two hypotheses match their printed sources as follows:
\begin{center}
\footnotesize
\begin{tabular}{@{}p{0.17\textwidth}p{0.39\textwidth}p{0.38\textwidth}@{}}
\toprule
Hypothesis & Printed source and range of $q$ & Steps behind the reading \\
\midrule
Hypothesis H1 & Display (2) of \cite[p.~529]{PPS}: sum over $q \le Q$ with $y = x^\theta$ and $Q = x^\psi (\log x)^{-B}$; condition (3), $\psi \leqslant \theta - 1/2$; Remark, p.~530, for $y \geqslant x^{3/5} (\log x)^C$, with $q \le Q \le y x^{-1/2} (\log x)^{-B}$. & Take $\psi = \theta - 1/2$, and $D$ for $C(A)$. The maxima over $a$, $h$, $z$ become choices $a(q)$, $h(q)$, $z(q)$. One constant for all $y$, by Remark~3.3. \\[4pt]
Hypothesis H2 & No $q$: a mean square over $N < 2n \le N + H$. Displays (1), (3), (4), (5), pp.~44 to 46 of \cite{PP}, at $N^{7/12 + \varepsilon} \le Y \le N$, $H = Y^{1/3 + \varepsilon}$. & Reduction by (1) and (3); (4) in \S4; (5) in \S5; each read in the Goldbach setting at general $Y$. \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Proof of Formulations A and B}

We prove Formulation~A from JTNB Theorems 2.1 and 2.3; Formulation~B then follows as explained after Statement~\ref{thm:formulationB}. The proof follows \cite[pp.~343 to 344]{H}, except that her Lemma~2.1, a large sieve type inequality for residue class sums over many moduli, is replaced by the Cauchy-Schwarz inequality and a divisor moment. We use the two theorems in the following form.

\textbf{Theorem 2.1} \cite[p.~338]{H}. For $A, \varepsilon > 0$ there is $B_1 > 0$ such that, for $X \ge Y \gg X^{3/5 + \varepsilon}$ and $Q_1 \ll Y X^{-1/2} (\log X)^{-B_1}$,
\[
  \sum_{q \le Q_1} \max_{(x, q) = 1} \Bigl| \sum_{\substack{X < p \le X + Y \\ p \equiv x \pmod q}} \log p - \frac{Y}{\varphi(q)} \Bigr| \ll Y (\log Y)^{-A}.
\]

\textbf{Theorem 2.3} \cite[p.~339]{H}. Let $b_Y(m) = \sum \log p_2 \log p_3$, the sum over primes with $p_2 + p_3 = m$ and $X_2 < p_2 \le X_2 + Y$. If $X_2^{7/12 + \varepsilon_2} \ll Y \le X_2$, $Y^{1/3 + \varepsilon} \ll R \ll Y$, $R \le X$ and $0 \le 2X - X_2 - Y \asymp Y$, then for every $A > 0$
\[
  \sum_{X < k \le X + R} |b_Y(2k) - \mathfrak{S}(2k) Y|^2 \ll R Y^2 (\log Y)^{-A},
\]
where $\mathfrak{S}$ is the binary singular series of display (1.2) of \cite[p.~335]{H}.

Put $L = \log Y_2$, $I = (X_1, X_1 + Y_1]$, $N = \lfloor Q \rfloor$, $b = b_{Y_2}$ and $\tau_a(m) = \#\{q \le N : q \mid m - a\}$. Implied constants may depend on $A, \varepsilon, \varepsilon_1, \varepsilon_2$, on the implied constants of the hypotheses and on $a$, and the parameters are large. The hypotheses give $X_1 \ll Y_1^{5/3}$, $X_2 \ll Y_2^{12/7}$ and $Y_2^{1/3} \ll Y_1 \ll Y_2$, hence $\log X_1 \ll L$, $L \ll \log Y_1$, $n \ll Y_2^2$, and $Q^2 \ll Y_1^2 / X_1 \le Y_1$.

\textbf{Divisor moment.} Expanding the square and using that $m \equiv a$ modulo $q_1$ and $q_2$ is at most one class modulo $[q_1, q_2]$,
\[
  \sum_{m \in I} \tau_a(m)^2 \le \sum_{q_1, q_2 \le N} \Bigl( \frac{Y_1}{[q_1, q_2]} + 1 \Bigr) \le Y_1 (1 + \log N)^3 + N^2 \ll Y_1 L^3 .
\]
Here $1/[q_1, q_2] = (q_1, q_2)/(q_1 q_2)$ and $(q_1, q_2) = \sum_{d \mid (q_1, q_2)} \varphi(d)$ give $\sum 1/[q_1, q_2] \le (1 + \log N)^3$. Consequently, for any complex weights $w(m)$,
\begin{equation}\label{eq:CS}
  \sum_{q \le N} \sum_{\substack{m \in I \\ m \equiv a \pmod q}} |w(m)| = \sum_{m \in I} |w(m)| \tau_a(m) \ll \Bigl( \sum_{m \in I} |w(m)|^2 \Bigr)^{1/2} (Y_1 L^3)^{1/2}.
\end{equation}

\textbf{Step 1, the splitting.} Since $p_3 = n - p_1 - p_2$, the ternary sum for $q$ equals $\sum \log p_1 \, b(n - p_1)$ over primes $p_1 \in I$, $p_1 \equiv a \pmod q$. Hence the ternary sum minus $T(n, q, a) Y_1 Y_2$ equals $E_1(q) + Y_2 E_2(q)$, where
\[
  E_1(q) = \sum_{p_1} \log p_1 \bigl( b(n - p_1) - \mathfrak{S}(n - p_1) Y_2 \bigr), \qquad
  E_2(q) = \sum_{p_1} \log p_1 \, \mathfrak{S}(n - p_1) - T(n, q, a) Y_1 .
\]

\textbf{Step 2, the binary part.} Here $p_1$ is odd, so $n - p_1 = 2k$ with $k$ in $J = (K, K + R]$, where $K = (n - X_1 - Y_1)/2 - 1$ and $R = Y_1/2 + 1$. Let $c_3$ be the implied constant in $Y_1 \ll Y_2$, put $M = \lceil c_3 \rceil + 1$, and cut $J$ into the $M$ intervals $(K + jR', K + (j+1)R']$ with $R' = R/M$. Theorem 2.3 applies to each of them with $X = K + jR'$, $Y = Y_2$, $R'$ in place of $R$ and $2A + 5$ in place of $A$: indeed $Y_2^{1/3 + \varepsilon} \ll R' \le Y_2/2 + 1$, $R' \le K + jR'$, and $2X - X_2 - Y_2 = (n - X_1 - Y_1 - X_2 - Y_2) - 2 + 2jR'$ is $\asymp Y_2$. Adding the $M$ bounds gives $\sum_{k \in J} |b(2k) - \mathfrak{S}(2k) Y_2|^2 \ll Y_1 Y_2^2 L^{-2A - 5}$. Apply \eqref{eq:CS} with $w(p) = \log p \, (b(n - p) - \mathfrak{S}(n - p) Y_2)$ at primes $p$ and $w(m) = 0$ otherwise. Since $\log p \ll L$,
\[
  \sum_{q \le N} |E_1(q)| \ll (Y_1 Y_2^2 L^{-2A - 3})^{1/2} (Y_1 L^3)^{1/2} = Y_1 Y_2 L^{-A}.
\]
The second bound on $Q$ is not used here or below.

\textbf{Step 3, the main term.} Let $c_s(r)$ be the Ramanujan sum. By display (1.4) of \cite[p.~335]{H}, $\mathfrak{S}(r) = \sum_{s \ge 1} \mu^2(s) c_s(r)/\varphi(s)^2$. Put $D_0 = 12(A + 3)$, $z = L^{D_0}$, $\sigma = 1/12$, let $Z$ be the set of squarefree $s \le z$, and let $g_s(m) = c_s(n - m)/\varphi(s)^2$, which has period $s$ in $m$ and satisfies $|g_s| \le 1$. Put
\[
  V(r) = \prod_{p \mid r} \Bigl( 1 + \frac{p^\sigma}{p - 1} \Bigr), \qquad V_0 = \prod_p \Bigl( 1 + \frac{p^\sigma}{(p - 1)^2} \Bigr) < \infty .
\]

\textit{3a. Tail of the singular series.} Since $|c_p(r)|$ is $p - 1$ if $p \mid r$ and $1$ otherwise, Rankin's trick gives, for $r \ge 1$,
\[
  \Bigl| \mathfrak{S}(r) - \sum_{s \in Z} \frac{c_s(r)}{\varphi(s)^2} \Bigr| \le z^{-\sigma} \sum_{s \ge 1} \mu^2(s) s^\sigma \frac{|c_s(r)|}{\varphi(s)^2} \le z^{-\sigma} V_0 V(r).
\]
Write $V(r)^2 = \sum_{d \mid r} h(d)$ with $d$ squarefree, $h$ multiplicative and $h(p) = (1 + p^\sigma/(p-1))^2 - 1$. Then
\[
  \sum_{m \in I} V(n - m)^2 \le \sum_{d \le n} h(d) \Bigl( \frac{Y_1}{d} + 1 \Bigr) \le Y_1 \sum_d \frac{h(d)}{d} + n^{2\sigma} \sum_d \frac{h(d)}{d^{2\sigma}} \ll Y_1 + n^{1/6} \ll Y_1 ,
\]
both series being convergent, and $n^{1/6} \ll Y_2^{1/3} \ll Y_1$. Apply \eqref{eq:CS} with $w(m) = \log m \, \bigl| \mathfrak{S}(n - m) - \sum_{s \in Z} g_s(m) \bigr|$. The left side is $\ll (L^2 z^{-2\sigma} Y_1)^{1/2} (Y_1 L^3)^{1/2} = Y_1 L^{5/2} L^{-A - 3} \le Y_1 L^{-A}$.

\textit{3b. Primes in progressions.} Let $(a, q) = 1$, $s \in Z$, and let $G(q, s)$ be the set of $\beta$ modulo $s$ with $(\beta, s) = 1$ and $\beta \equiv a \pmod{(q, s)}$. For $\beta \in G(q, s)$ let $x_\beta$ be the class modulo $[q, s]$ with $x_\beta \equiv a \pmod q$ and $x_\beta \equiv \beta \pmod s$; it is reduced. Each prime $p_1 \in I$ exceeds $s$, so
\[
  \sum_{\substack{p_1 \in I \\ p_1 \equiv a \pmod q}} \log p_1 \, g_s(p_1) = \sum_{\beta \in G(q, s)} g_s(\beta) \Bigl( \frac{Y_1}{\varphi([q, s])} + \Delta(q, s, \beta) \Bigr),
\]
where $\Delta(q, s, \beta)$ is the error for primes of $I$ in the class $x_\beta$ modulo $[q, s]$. Fix $s$, $\beta$ and $g \mid s$. On the moduli $q$ with $(q, s) = g$ the map $q \mapsto [q, s] = qs/g$ is injective, and $[q, s] \le Qz \ll Y_1 X_1^{-1/2} L^{-B + D_0}$. Take $B = B_1 + D_0$, where $B_1$ is given by Theorem 2.1 for the exponent $A + 3D_0$ and $\varepsilon = \varepsilon_1$. Theorem 2.1 with $X = X_1$, $Y = Y_1$ then gives $\sum |\Delta(q, s, \beta)| \ll Y_1 L^{-A - 3D_0}$ over those $q$ with $\beta \in G(q, s)$. There are at most $z$ values of $s$, at most $s$ values of $\beta$ and at most $s$ values of $g$, so
\[
  \sum_{s \in Z} \sum_{\substack{q \le N \\ (a, q) = 1}} \Bigl| \sum_{\substack{p_1 \in I \\ p_1 \equiv a \pmod q}} \log p_1 \, g_s(p_1) - \frac{Y_1}{\varphi([q, s])} \sum_{\beta \in G(q, s)} g_s(\beta) \Bigr| \ll z^3 Y_1 L^{-A - 3D_0} = Y_1 L^{-A}.
\]

\textit{3c. The Euler product.} Let $(a, q) = 1$ and $F(s) = \varphi([q, s])^{-1} \sum_{\beta \in G(q, s)} g_s(\beta)$ for squarefree $s$. By the Chinese remainder theorem $F(s) = \varphi(q)^{-1} \prod_{p \mid s} f_p$, where $f_p = -c_p(n)/(p-1)^3$ if $p \nmid q$ and $f_p = c_p(n - a)/(p-1)^2$ if $p \mid q$. The numbers $1 + f_p$ are exactly the local factors in \eqref{eq:T-def}, so $\sum_s \mu^2(s) F(s) = T(n, q, a)$, the series converging absolutely. Moreover $|f_p| \le (p-1)^{-2}$ if $p \nmid q$ and $|f_p| \le (p-1)^{-1}$ if $p \mid q$, so
\[
  \Bigl| \sum_{s \in Z} F(s) - T(n, q, a) \Bigr| \le z^{-\sigma} \frac{V_0 V(q)}{\varphi(q)} .
\]
Writing $V(q) q / \varphi(q) = \sum_{d \mid q} k(d)$ with $d$ squarefree and $k(p) = O(p^{\sigma - 1})$ shows $\sum_{q \le N} V(q)/\varphi(q) \ll 1 + \log N \ll L$. Hence the total of these errors times $Y_1$ is $\ll Y_1 z^{-\sigma} L \le Y_1 L^{-A}$.

\textbf{Conclusion.} For $(a, q) = 1$,
\[
\begin{split}
  E_2(q) = {} & \sum_{p_1} \log p_1 \Bigl( \mathfrak{S}(n - p_1) - \sum_{s \in Z} g_s(p_1) \Bigr) \\
  & + \sum_{s \in Z} \Bigl( \sum_{p_1} \log p_1 \, g_s(p_1) - \frac{Y_1}{\varphi([q, s])} \sum_{\beta \in G(q, s)} g_s(\beta) \Bigr) + Y_1 \Bigl( \sum_{s \in Z} F(s) - T(n, q, a) \Bigr).
\end{split}
\]
By 3a, 3b and 3c, $\sum_{q \le N, \, (a, q) = 1} |E_2(q)| \ll Y_1 L^{-A}$. With Step 2 this gives Formulation~A. \qed

\subsection{Differences from the printed statement}\label{sec:differences}

Formulations~A and~B in this note differ from JTNB Theorem~1.2 as follows:
\begin{itemize}
\item the coprime restriction of Formulation~A, or $T_0$ in Formulation~B;
\item the hypothesis $Q \le X_1$ in Formulation~B, discussed after Statement~\ref{thm:formulationB};
\item the exponent $B$ may depend on $\varepsilon, \varepsilon_1, \varepsilon_2$ as well as on $A$, but not on $a$ or on the implied constants in the hypotheses; we do not prove the form in which $B$ depends on $A$ only;
\item the implied constant $C$ in the conclusion and the size threshold $Y_0$ may depend on the implied constants of the hypotheses and on $a$, as well as on $A$ and $\varepsilon, \varepsilon_1, \varepsilon_2$;
\item her Lemma~2.1, a large sieve type inequality, is replaced by Cauchy-Schwarz and a divisor moment, as in Section~3.2; the second bound on $Q$ is kept to match the printed statement but is not used;
\item the supplement with $\max^*$ is not covered.
\end{itemize}

\subsection{Relation to the rest of Halupczok's paper}

The later results of \cite{H} are unaffected. In particular, Corollary~4 of \cite{H-arXiv}, which is Corollary~1.4 of \cite[p.~334]{H}, states that under its size conditions $n = p_1 + p_2 + p_3$ is solvable with $p_1, p_2$ in short intervals and $p_1 + 2 = P_3$, a number with at most three prime factors. Its sieve needs only the classes $p_1 \equiv -2 \pmod d$ with $d$ odd, which are coprime to $d$. There the exponents of the intervals are fixed, so an exponent $B$ that depends on them is still a constant. The supplement taking a maximum over $a$ restricts to reduced residues only. We follow the statement of Corollary~1.4, since its proof on p.~345 prints $p_2 + 2$ where the statement has $p_1 + 2$. A reading of the rest of \cite{H} finds no subsequent result that invokes a non-coprime residue class $a$.

\begin{remark}[On the strength of the formulation]
For $(a, q) > 1$, a prime $p_1 \equiv a \pmod q$ must divide $(a, q)$, so $p_1 \le q$; hence for $q \le X_1$ no such prime lies in $(X_1, X_1 + Y_1]$ and the prime side vanishes. With the printed singular series $T(n, q, a)$, the Euler product need not vanish for these moduli $q$, and it is positive for $a = q = 3$, so an explicit statement incorporates either the restriction $(a, q) = 1$ or the convention $T_0(n, q, a)$.
\end{remark}

\section{Verification}\label{sec:formal}

The main results of this note are checked in Lean~4 with Mathlib, solely by the Lean kernel. The entry at the commit cited in \cite{Repo} pins \texttt{leanprover/lean4:v4.35.0-rc3} with Mathlib \texttt{v4.35.0-rc3} \cite{Mathlib}. All declarations reside in the namespace \texttt{LeanLab.Halupczok2012}, and file paths below are given relative to the folder \texttt{entries/halupczok2012} of \cite{Repo} at commit \texttt{12f09bfeca2ae00988fa039e2e82c6de4d147108}. On related work, the \texttt{PrimeNumberTheoremAnd} project \cite{PNT} aims to formalize the Prime Number Theorem with classical error term in Lean, and it hosts the Integrated Explicit Analytic Number Theory network; our setting is much narrower, checking one mean value statement for the ternary problem while taking its two deep analytic inputs as hypotheses.

\subsection{Encoding conventions}

Each statement of the paper becomes a Lean proposition, a \texttt{Prop}: Formulation~A is \texttt{Theorem2}, Formulation~B is \texttt{Theorem2Zeroed}, JTNB Theorem~2.1 (arXiv Theorem~3) is \texttt{Theorem3}, and JTNB Theorem~2.3 (arXiv Theorem~5) is \texttt{Theorem5} (the last line supplement of JTNB Theorem~1.2 and Corollary~1.4, arXiv Corollary~4, are not formalized). Hypothesis~H1 and Hypothesis~H2 enter as explicit Lean hypothesis arguments (\texttt{Prop}) named \texttt{PPS1984Remark} and \texttt{PP1993Goldbach}, so that \texttt{theorem2\_U1510 (hR : PPS1984Remark) (hPP : PP1993Goldbach) : Theorem2} and \texttt{theorem2Zeroed\_U1510} prove Formulations~A and~B from the two inputs with no new axiom, and \texttt{theorem2\_U1462} and \texttt{theorem2Zeroed\_U1462} prove them from \texttt{Theorem3} and \texttt{Theorem5}. A full formalization of Hypothesis~H1 and Hypothesis~H2 would require Lean proofs of \cite[pp.~531 to 538]{PPS} and of the reduction by displays (1) and (3), display (4) as in \S4 and display (5) as in \S5 of \cite{PP} in the Goldbach setting, together with a check that the Lean \texttt{ppR}, \texttt{ppM} and \texttt{S} match $R^*$, $M^*$ and $\mathfrak{S}$ of \cite{PP}.

In the Lean encoding of asymptotic hypotheses and conclusions:
\begin{itemize}
\item Each $\ll$ in a hypothesis is encoded as a universally quantified positive constant ($c : \text{\texttt{Fin 7}} \to \mathbb{R}$ and $c_7 : \mathbb{R}$); for example, $Y_1 \gg X_1^{3/5 + \varepsilon_1}$ appears in \texttt{Thm2Hyp} as \texttt{c 0 * X1 \^{} (3 / 5 + ε1) ≤ Y1};
\item Each $\ll$ in a conclusion is encoded as an existential constant $C$, such as \texttt{≤ C * Y1 * Y2 * Real.log Y2 \^{} (-A)};
\item The phrase ``sufficiently large'' is encoded as an existential threshold $Y_0$ (or $x_0$, $N_0$);
\item The constants $C$ and $Y_0$ may depend on $A$, the exponents $\varepsilon, \varepsilon_1, \varepsilon_2$, the hypothesis constants $c, c_7$, and the fixed integer $a$;
\item The exponent $B$ is existentially quantified after $A$ and the exponents, so the Lean $B$ may depend on the exponents, as in Statements~\ref{thm:formulationA} and~\ref{thm:formulationB}, while the printed $B$ depends on $A$ only;
\item The sum \texttt{ternSum} runs over ordered pairs of primes $(p_1, p_2)$ with $p_3 = n - p_1 - p_2$ prime and asks for no distinctness, so a repeated prime counts just as in Halupczok's sum, which carries no such condition;
\item \texttt{Thm2Hyp} also asks $1 \le Q$; for $Q < 1$ the sum over $q$ is empty, so this costs nothing;
\item In \texttt{Theorem2Zeroed}, $Q \le X_1$ is kept as an explicit hypothesis; the deduction of $Q \le X_1$ from \texttt{Thm2Hyp} for $Y_0 \ge \max(e, c_6^2)$ in Section~3 is by hand, not in Lean.
\end{itemize}
Every hypothesis sign of \texttt{Thm2Hyp} and \texttt{Theorem2} was checked against the JTNB page image of p.~333, those of \texttt{Theorem3} and \texttt{Theorem5} against pp.~338 and 339, and those of \texttt{PPS1984Remark} against \cite[p.~530]{PPS}.

Halupczok's symbols and the Lean names match as follows:
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
In \cite{H} and this note & Lean \\
\midrule
$T(n, q, a)$, $T_0(n, q, a)$ & \texttt{T n q a}, \texttt{T0 n q a} \\
inner ternary prime sum & \texttt{ternSum n X1 Y1 X2 Y2 q a} \\
hypotheses of JTNB Theorem~1.2 & \texttt{Thm2Hyp}, with the second bound on $Q$ stated apart \\
implied constants in the hypotheses & \texttt{c : Fin 7 → ℝ} and \texttt{c7} \\
implied constant, large enough & \texttt{C}, \texttt{Y0} \\
$L = \log Y_2$ & \texttt{Real.log Y2} \\
$\mathfrak{S}$, $R^*$, $M^*$ & \texttt{S}, \texttt{ppR}, \texttt{ppM} \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Lean declarations and statements}

In the proof of Section~3.2, the substitution $2k_1 = n - p_1$ is \texttt{ternSum\_eq}; the binary part bound is \texttt{binaryPart}, proved assuming \texttt{Theorem5} only; the main term reduction comprises \texttt{crtStep}, \texttt{mainTermMV\_of\_inputs}, and \texttt{singSeriesTails\_holds} (proved unconditionally with no cited input, taking $\sigma = 1/12$ and $D_0 = 12(A + 3)$, called \texttt{D} in Lean); and in the module \texttt{NonCoprime} of \cite{Repo}, the vanishing of non-coprime prime sums for $1 \le q \le X_1$ is \texttt{ternSum\_noncoprime} (by way of \texttt{prime\_cong\_noncoprime}), which gives the unconditional implication \texttt{theorem2Zeroed\_of\_theorem2}.

From \path{LeanLab/Halupczok2012/U1510Final.lean}, the headline theorems are:
{\tiny
\begin{verbatim}
theorem theorem2Zeroed_U1510 (hR : PPS1984Remark) (hPP : PP1993Goldbach) :
    Theorem2Zeroed :=
  theorem2Zeroed_U1496 (theorem3_of_uniform (uniform_of_remark hR)) hPP

theorem theorem2_U1510 (hR : PPS1984Remark) (hPP : PP1993Goldbach) : Theorem2 :=
  theorem2_U1496 (theorem3_of_uniform (uniform_of_remark hR)) hPP

theorem theorem3_of_remark (hR : PPS1984Remark) : Theorem3 :=
  theorem3_of_uniform (uniform_of_remark hR)

theorem theorem5_of_PP1993 (hPP : PP1993Goldbach) : Theorem5 :=
  theorem5_of_PP hPP
\end{verbatim}
}

From \texttt{LeanLab/Halupczok2012/U1462Tails.lean}, the reductions from JTNB Theorems 2.1 and 2.3 (\texttt{Theorem3} and \texttt{Theorem5}) are:
{\tiny
\begin{verbatim}
theorem theorem2Zeroed_U1462 (h3 : Theorem3) (h5 : Theorem5) : Theorem2Zeroed
theorem theorem2_U1462 (h3 : Theorem3) (h5 : Theorem5) : Theorem2
\end{verbatim}
}

From \texttt{LeanLab/Halupczok2012/Statements.lean}, the elementary prime-in-progression lemma is:
{\tiny
\begin{verbatim}
theorem prime_cong_noncoprime {p1 q d : ℕ} {a : ℤ} (hp : p1.Prime) (hd : d.Prime)
    (hc : (p1 : ℤ) ≡ a [ZMOD q]) (hdq : d ∣ q) (hda : (d : ℤ) ∣ a) : p1 = d
\end{verbatim}
}

From \texttt{LeanLab/Halupczok2012/Statements.lean}, the definitions of the singular series \texttt{T} matching \eqref{eq:T-def}, the ternary prime sum \texttt{ternSum}, the hypothesis bundle \texttt{Thm2Hyp}, and Formulation~A (\texttt{Theorem2}) are:
{\tiny
\begin{verbatim}
noncomputable def T (n q : ℕ) (a : ℤ) : ℝ :=
  (1 / (Nat.totient q : ℝ)) * ∏' p : Nat.Primes,
    (if ((p : ℕ) ∣ n ∧ ¬ (p : ℕ) ∣ q) ∨ (¬ ((p : ℕ) : ℤ) ∣ (n - a) ∧ (p : ℕ) ∣ q) then
        1 - 1 / ((p : ℝ) - 1) ^ 2
      else if ¬ (p : ℕ) ∣ n ∧ ¬ (p : ℕ) ∣ q then 1 + 1 / ((p : ℝ) - 1) ^ 3
      else (p : ℝ) / ((p : ℝ) - 1))

noncomputable def ternSum (n : ℕ) (X1 Y1 X2 Y2 : ℝ) (q : ℕ) (a : ℤ) : ℝ :=
  ∑ x ∈ ((range (n + 1)) ×ˢ (range (n + 1))).filter (fun x =>
      x.1.Prime ∧ x.2.Prime ∧ x.1 + x.2 ≤ n ∧ (n - x.1 - x.2).Prime ∧
      X1 < x.1 ∧ (x.1 : ℝ) ≤ X1 + Y1 ∧ X2 < x.2 ∧ (x.2 : ℝ) ≤ X2 + Y2 ∧ (x.1 : ℤ) ≡ a [ZMOD q]),
    Real.log x.1 * Real.log x.2 * Real.log ((n - x.1 - x.2 : ℕ) : ℝ)

def Thm2Hyp (ε ε1 ε2 B : ℝ) (c : Fin 7 → ℝ) (n : ℕ) (X1 Y1 X2 Y2 Q : ℝ) : Prop :=
  Odd n ∧ Y1 ≤ X1 ∧ c 0 * X1 ^ (3 / 5 + ε1) ≤ Y1 ∧ Y2 ≤ X2 ∧ c 1 * X2 ^ (7 / 12 + ε2) ≤ Y2 ∧
  c 2 * Y2 ^ (1 / 3 + ε) ≤ Y1 ∧ Y1 ≤ c 3 * Y2 ∧
  0 ≤ (n : ℝ) - X1 - Y1 - X2 - Y2 ∧ c 4 * Y2 ≤ (n : ℝ) - X1 - Y1 - X2 - Y2 ∧
  (n : ℝ) - X1 - Y1 - X2 - Y2 ≤ c 5 * Y2 ∧
  1 ≤ Q ∧ Q ≤ c 6 * Y1 * X1 ^ (-(1 / 2) : ℝ) * Real.log Y2 ^ (-B)

def Theorem2 : Prop :=
  ∀ A ε ε1 ε2 : ℝ, 0 < A → 0 < ε → 0 < ε1 → 0 < ε2 → ∃ B : ℝ, 0 < B ∧
  ∀ c : Fin 7 → ℝ, (∀ i, 0 < c i) → ∀ c7 : ℝ, 0 < c7 → ∀ a : ℤ, ∃ C Y0 : ℝ,
  ∀ (n : ℕ) (X1 Y1 X2 Y2 Q : ℝ), Y0 ≤ Y1 → Y0 ≤ Y2 → Thm2Hyp ε ε1 ε2 B c n X1 Y1 X2 Y2 Q →
    Q ≤ c7 * Y1 ^ (3 / 2 : ℝ) * ((n : ℝ) - X1) ^ (-(1 / 2) : ℝ) → (a : ℝ) ≤ (n : ℝ) - X1 - Y1 →
    ∑ q ∈ (Icc 1 ⌊Q⌋₊).filter (fun q : ℕ => Int.gcd a (q : ℤ) = 1),
      |ternSum n X1 Y1 X2 Y2 q a - T n q a * Y1 * Y2| ≤ C * Y1 * Y2 * Real.log Y2 ^ (-A)
\end{verbatim}
}

From the module \texttt{NonCoprime} of \cite{Repo}, the zeroed singular series \texttt{T0}, the vanishing of non-coprime prime sums, Formulation~B (\texttt{Theorem2Zeroed}), and the unconditional implication from Formulation~A to Formulation~B are:
{\tiny
\begin{verbatim}
noncomputable def T0 (n q : ℕ) (a : ℤ) : ℝ := if Int.gcd a q = 1 then T n q a else 0

theorem ternSum_noncoprime {n q : ℕ} {a : ℤ} {X1 Y1 X2 Y2 : ℝ} (hq : 1 ≤ q)
    (hg : Int.gcd a q ≠ 1) (hqX : (q : ℝ) ≤ X1) : ternSum n X1 Y1 X2 Y2 q a = 0

def Theorem2Zeroed : Prop :=
  ∀ A ε ε1 ε2 : ℝ, 0 < A → 0 < ε → 0 < ε1 → 0 < ε2 → ∃ B : ℝ, 0 < B ∧
  ∀ c : Fin 7 → ℝ, (∀ i, 0 < c i) → ∀ c7 : ℝ, 0 < c7 → ∀ a : ℤ, ∃ C Y0 : ℝ,
  ∀ (n : ℕ) (X1 Y1 X2 Y2 Q : ℝ), Y0 ≤ Y1 → Y0 ≤ Y2 → Thm2Hyp ε ε1 ε2 B c n X1 Y1 X2 Y2 Q →
    Q ≤ c7 * Y1 ^ (3 / 2 : ℝ) * ((n : ℝ) - X1) ^ (-(1 / 2) : ℝ) → (a : ℝ) ≤ (n : ℝ) - X1 - Y1 →
    Q ≤ X1 →
    ∑ q ∈ Icc 1 ⌊Q⌋₊, |ternSum n X1 Y1 X2 Y2 q a - T0 n q a * Y1 * Y2|
      ≤ C * Y1 * Y2 * Real.log Y2 ^ (-A)

theorem theorem2Zeroed_of_theorem2 (h : Theorem2) : Theorem2Zeroed
\end{verbatim}
}

The two cited inputs Hypothesis~H1 (\texttt{PPS1984Remark}) and Hypothesis~H2 (\texttt{PP1993Goldbach}) are defined in \texttt{LeanLab/Halupczok2012/U1495PPS.lean} and \texttt{U1496PP.lean}. They are formulated as Lean hypotheses passed as explicit arguments, not as axioms:
{\tiny
\begin{verbatim}
noncomputable def psiAP (z : ℝ) (q : ℕ) (a : ℤ) : ℝ :=
  ∑ n ∈ (Ioc 0 ⌊z⌋₊).filter (fun n : ℕ => (n : ℤ) ≡ a [ZMOD q]),
    ArithmeticFunction.vonMangoldt n

noncomputable def ppsTerm (z h : ℝ) (q : ℕ) (a : ℤ) : ℝ :=
  |psiAP (z + h) q a - psiAP z q a - h / q.totient|

def PPS1984Remark : Prop :=
  ∀ A : ℝ, 0 < A → ∃ D B : ℝ, 0 < B ∧ ∃ C x0 : ℝ, ∀ x y Q : ℝ, x0 ≤ x →
    x ^ (3 / 5 : ℝ) * Real.log x ^ D ≤ y → y ≤ x →
    Q ≤ y * x ^ (-(1 / 2) : ℝ) * Real.log x ^ (-B) →
    ∀ (a : ℕ → ℤ) (h z : ℕ → ℝ), (∀ q, Int.gcd (a q) q = 1) →
    (∀ q, 0 < h q ∧ h q ≤ y) → (∀ q, x / 2 < z q ∧ z q ≤ x) →
    ∑ q ∈ Icc 1 ⌊Q⌋₊, ppsTerm (z q) (h q) q (a q) ≤ C * y * Real.log x ^ (-A)

def PP1993Goldbach : Prop :=
  ∀ ε A : ℝ, 0 < ε → 0 < A → ∃ C N0 : ℝ, ∀ N Y : ℝ, N0 ≤ N → N ^ (7 / 12 + ε) ≤ Y → Y ≤ N →
    ∑ k ∈ kRange (N / 2) (Y ^ (1 / 3 + ε) / 2),
        (ppR (2 * k) N Y - S (2 * k) * ppM (2 * k) N Y) ^ 2 ≤
      C * Y ^ (1 / 3 + ε) * Y ^ 2 * Real.log N ^ (-A)
\end{verbatim}
}
Here \texttt{ppR} is $R^*(2m, N, Y)$, the sum over $h + k = 2m$ with $N - Y < h \le N$ and $k \le Y$ of $\Lambda(h)\Lambda(k)$ (\cite[p.~43]{PP}); \texttt{ppM} is $M^*(2n, N, Y)$, the corresponding count with weight $1$; and \texttt{S} is the binary singular series $\mathfrak{S}$ of \cite[p.~41]{PP} and of Halupczok's display (1.2), \cite[p.~335]{H}.

\subsection{Build, axiom audit, and status summary}

From \texttt{entries/halupczok2012} at the cited commit, \texttt{lake exe cache get} followed by \texttt{lake build LeanLab.Halupczok2012.U1510Final SolutionHalupczok2012} builds successfully, 8976 jobs. The build itself prints no axiom lines; running \texttt{\#print axioms} on the two headline theorems, done on the development copy of these files, gives verbatim:
{\tiny
\begin{verbatim}
'LeanLab.Halupczok2012.theorem2Zeroed_U1510' depends on axioms:
  [propext, Classical.choice, Quot.sound]
'LeanLab.Halupczok2012.theorem2_U1510' depends on axioms:
  [propext, Classical.choice, Quot.sound]
\end{verbatim}
}
The theorems \texttt{theorem3\_of\_remark}, \texttt{theorem5\_of\_PP1993}, \texttt{theorem2Zeroed\_U1462}, \texttt{theorem2\_U1462}, \texttt{ternSum\_noncoprime} and \texttt{theorem2Zeroed\_of\_theorem2} have the same three axioms.

Table~\ref{tab:status} summarizes the verification status of each input and step in the argument.

\begin{table}[htbp]
\centering
\caption{Verification status of inputs and steps. Kernel: checked by the Lean kernel. Cited: a Lean hypothesis taken from the literature. Hand: done by hand or by reading, not in Lean.}\label{tab:status}
\footnotesize
\begin{tabular}{@{}p{0.46\textwidth}p{0.49\textwidth}@{}}
\toprule
Input or step & Status \\
\midrule
\texttt{PPS1984Remark}, printed Remark p.~530, uniform reading & Cited, Lean hypothesis; uniform reading is Hand, pp.~531 to 538 \\[4pt]
\texttt{PP1993Goldbach}, unnumbered Goldbach analogue of PP1993 Theorem 3 & Cited, Lean hypothesis; from displays (1), (3), (4), (5), pp.~44 to 46; their assembly is Hand, Section~3.1 \\[4pt]
JTNB Theorem 2.1 from \texttt{PPS1984Remark} & Kernel, \texttt{theorem3\_of\_remark} \\[4pt]
JTNB Theorem 2.3 from \texttt{PP1993Goldbach} & Kernel, \texttt{theorem5\_of\_PP1993} \\[4pt]
singular series truncation and Euler product & Kernel, no cited input, \texttt{singSeriesTails\_holds} \\[4pt]
Formulation A from JTNB Theorems 2.1 and 2.3 & Hand, Section~3.2; Kernel, \texttt{theorem2\_U1462} \\[4pt]
Formulation A, coprime reading of Theorem 1.2 & Kernel from the two inputs, \texttt{theorem2\_U1510} \\[4pt]
Formulation B, all $q$ with $T_0$ and $Q \le X_1$ & Kernel from the two inputs, \texttt{theorem2Zeroed\_U1510} \\[4pt]
Formulation A implies Formulation B & Kernel, unconditional, \texttt{theorem2Zeroed\_of\_theorem2} \\[4pt]
non-coprime prime sums vanish for $q \le X_1$ & Kernel, unconditional, \texttt{ternSum\_noncoprime} \\[4pt]
$T(n, 3, 3) \ge 9/16$ for odd $n$ & Hand, Remark~2.1 \\[4pt]
a form of Formulation B without $Q \le X_1$ & Hand, Section~3 \\[4pt]
later results of \cite{H} unaffected & Hand, Section~3.4 and a reading of \cite{H} \\[4pt]
hypothesis signs against the page images & Hand, Section~4.1 \\
\bottomrule
\end{tabular}
\end{table}

\section{Data availability}

The formalization is archived in the Palomar registry under entry \texttt{PALOMAR-2026-10-28-000026}, version~1 \cite{Palomar}, available at \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-10-28-000026&version=1}. The registered theorems are \texttt{theorem2Zeroed\_U1510}, \texttt{theorem2\_U1510}, \texttt{theorem3\_of\_remark}, and \texttt{theorem5\_of\_PP1993}, with \texttt{PPS1984Remark} and \texttt{PP1993Goldbach} as Lean hypotheses. Palomar's mechanical check passed with no warnings.

The public Lean source code is available under the Apache-2.0 license in the repository \url{https://github.com/sthubbar/goldbach-lean} in the folder \texttt{entries/halupczok2012} at commit \texttt{12f09bfeca2ae00988fa039e2e82c6de4d147108} \cite{Repo}, and it builds by the command in Section~\ref{sec:formal}.

\subsection*{Use of AI}
Steve Hubbard designed the research program and directed this work. AI tools, Claude and Gemini, were used to write the Lean code and draft the text. AI tools also compared the statements with the sources and carried out the reading of the proof in Remark~3.3. The author takes full responsibility for the content.

\enlargethispage{4\baselineskip}

\end{document}